\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,tabularx,enumitem}
\usepackage[a4paper,textwidth=6.3in,textheight=9.0in,centering]{geometry}
\usepackage{microtype}
\usepackage{needspace}
\usepackage{xcolor}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=green!35!black,urlcolor=blue!50!black,pdftitle={Explicit Near-Quadratic abc Inequalities from Cyclotomic Covers},pdfauthor={Quanxi Ju}]{hyperref}

\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\OO}{\mathcal O}
\newcommand{\SR}{\mathcal S}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\dm}{\,\mathrm d\mu}
\newcommand{\one}{\mathbf 1}
\DeclareMathOperator{\rad}{rad}

\newcommand{\prg}[1]{\texttt{#1}}

\setlist{leftmargin=1.8em,itemsep=2pt,topsep=3pt}
\allowdisplaybreaks[2]
\title[Explicit Near-Quadratic $abc$ Inequalities]{Explicit Near-Quadratic $abc$ Inequalities from Cyclotomic Covers}
\author{Quanxi Ju}
\email{kiku.senji.02@gmail.com}
\thanks{The mathematical derivations, verification scripts, and computations were carried out with AI assistance (GPT-6.3 Astra), and the English manuscript was prepared and edited with Antigravity; the author has not personally checked the proofs or computations. The verification scripts and run logs are archived at \mbox{\url{https://github.com/fbhou/abc-near-quadratic}}.}
\date{December 21, 2026}

\begin{document}
{\footnotesize\fontencoding{OT1}\selectfont}

\begin{abstract}
Let $a,b,c$ be coprime positive integers with $a+b=c$, and write $R=\operatorname{rad}(abc)$.
Using the absolute spectral height inequalities on the projective line, we prove that for every
positive multiple $N$ of $12$,
$(1/2-8/(5N))\log c\le (1-1/N)\log R+3(N^2-4)\log^2 N$.
For every $0<\varepsilon\le 1$ this yields
$c\le \exp\bigl(O(\varepsilon^{-2}\log^2(2/\varepsilon))\bigr)R^{2+\varepsilon}$
with an explicit constant, and choosing $N$ as a function of $R$ gives
$\log c\le 2\log R+O\bigl((\log R)^{2/3}(\log\log R)^{2/3}\bigr)$ as $R\to\infty$.
The proof tests all real embeddings of the maximal real cyclotomic field
$\mathbb{Q}(\zeta_N+\zeta_N^{-1})$ on a common cyclic cover of degree $N$, using
Lagrange-interpolated diagonal Pad\'e polynomials whose infinite single-layer surplus cancels the
flag charge identically via the Euler cosine product and $\Phi_N(1)=1$, while a single order-two
band supplies a strict surplus. A refined three-layer computation using two placements, primitive
Pad\'e scaling, and cross-embedding Frobenius congruences substantially lowers the height thresholds
for pure bounds $c<R^K$ across $K\in[2.01,2.6]$, independently of any exhaustive search of small
triples. Verification scripts and run logs are available at
\url{https://github.com/fbhou/abc-near-quadratic}.
\end{abstract}

\maketitle

\section{Introduction and main results}\label{sec:intro}

For a positive integer $n$ let $\rad(n)=\prod_{p\mid n}p$ denote its radical. The $abc$ conjecture
of Masser and Oesterl\'e \cite{Ma,Oe} predicts that for every $\varepsilon>0$ there exists
$K_\varepsilon$ such that $c\le K_\varepsilon\rad(abc)^{1+\varepsilon}$ for all coprime positive
integers with $a+b=c$. Classical estimates \cite{ST,SY1,SY2} give upper bounds for $c$ that are
exponential in a power of the radical. The recent effective $abc$ theorem of \cite{A} gives a power
bound with a tower-exponential constant, while \cite{J} obtains the constant-free cubic inequality
$c<\rad(abc)^3$ for all $abc$-triples (with the large-height analytic bound valid for
$c\ge 2^{1064}$).

In this paper we extend the cyclic-cover spectral method of \cite{J} from degree $12$ over
$\Q(\sqrt3)$ to general cyclic covers of degree $N$ over the maximal real cyclotomic subfield
$F=\Q(\zeta_N+\zeta_N^{-1})$. Testing all real embeddings of $F$ simultaneously triggers an exact
cyclotomic cancellation between the infinite single-layer Pad\'e surplus and the flag charge,
driving the exponent down to $2+\varepsilon$ with a completely explicit, polynomial-in-$\varepsilon^{-1}$
logarithmic additive term.

Throughout, $a,b,c$ are coprime positive integers with $a+b=c$; after swapping the summands we
assume $a\le b$. We write $R=\rad(abc)$ and $H=\log c$, where $\log$ denotes the natural logarithm.
Our main inputs are the independent-order spectral comparison
\cite[Theorem~10.2, Lemma~10.3, and~(10.7)]{H} and the local framework of \cite[\S\S2--5]{J}, whose
extensions to general cyclic degree we specify below.

\begin{theorem}\label{thm:main}
For every positive multiple $N$ of $12$ one has
\begin{equation}\label{eq:main}
 \boxed{\displaystyle
 \left(\frac12-\frac{8}{5N}\right)\log c
 \ \le\ \left(1-\frac1N\right)\log R+3(N^2-4)\log^2 N .}
\end{equation}
In particular, the coefficient of $\log R$ after division is $2+22/(5N-16)$.
\end{theorem}

\begin{corollary}\label{cor:eps}
If $0<\varepsilon\le1$, let
$N=12\left\lceil (16+22/\varepsilon)/60\right\rceil$. Then
\[
 c\le \exp\!\left(\frac{30N(N^2-4)}{5N-16}\log^2 N\right) R^{2+\varepsilon}.
\]
If $K>2+22/(5N-16)$, the pure inequality $c<R^K$ holds whenever
\begin{equation}\label{eq:cutoff}
 \log_2 c>
 \frac{3(N^2-4)\log^2N}
 {\bigl(\frac12-\frac{8}{5N}-(1-\frac1N)/K\bigr)\log2}.
\end{equation}
\end{corollary}

The large additive term in \eqref{eq:main} comes from explicit uniform upper bounds on the spectral
costs. Keeping it visible separates height-dependent exponents from a uniform constant-free
exponent. In particular, choosing $N$ as a function of $R$ of order
$(\log R/(\log\log R)^2)^{1/3}$ yields
\[
 \log c\le2\log R+
 O\!\left((\log R)^{2/3}(\log\log R)^{2/3}\right)
 \qquad (R\longrightarrow\infty).
\]

\needspace{5\baselineskip}
\begin{remark}\label{rem:scope}
We record the scope of the analytic and computational parts of the proof.
\begin{enumerate}
\item Theorem~\ref{thm:main} and Corollary~\ref{cor:eps} are proved analytically in
Sections~\ref{sec:marks}--\ref{sec:cost} without exhaustive searches of small triples. The script
\prg{check.py} verifies the scalar inequalities in Section~\ref{sec:cost}, checks the Pad\'e
identity of Lemma~\ref{lem:poly} on $280$ sample parameter triples, and computes the conservative
thresholds of Table~\ref{tab:uniform} using rational logarithm enclosures.
\item Section~\ref{sec:short} gives a sharper finite-band refinement (Theorem~\ref{thm:short},
Table~\ref{tab:short}) using three layers, two placements, primitive Pad\'e scaling, and
cross-embedding Frobenius congruences. The script \prg{finite.py} certifies the $11$ parameter rows
in exact rational and directed-rounding integer arithmetic, and \prg{audit.py} independently checks
five smaller profiles together with $40{,}984$ Laurent congruences.
\item Because the additive term in \eqref{eq:main} grows with $N$, neither Theorem~\ref{thm:main}
nor Theorem~\ref{thm:short} implies the uniform pure bound $c<R^2$ for all triples. No part of the
argument has been formalized in a proof assistant.
\end{enumerate}
\end{remark}

\subsection{Choice of field and metric}\label{sec:field}
Let $\zeta=\exp(2\pi i/N)$, $F=\Q(\zeta+\zeta^{-1})$, and
\[
 J_N=\{1\le j<N/2:\gcd(j,N)=1\},\qquad
 g=|J_N|=[F:\Q]\le N/6.
\]
The degree bound follows from $6\mid N$. We work in a finite Galois extension $E/\Q$ containing
$\zeta$ and all points appearing in the argument. For each local calculation one may pass to the
unramified extension containing the entries of the split matrix. At a finite place $v$ over $p$ we
normalize the valuation by $v(p)=1$ and write $n_v=[E_v:\Q_p]/[E:\Q]$. A weight $w_v$ is given in
units of $\log p$. For $j\in J_N$ put
\[
 Q_j=\begin{pmatrix}1&\zeta^j\\1&\zeta^{-j}\end{pmatrix},\qquad
 L_j(V)=(V,1)Q_j.
\]
The determinants of $Q_j$ are units. Indeed, $N/2$ has at least two distinct prime factors, hence
$\Phi_{N/2}(1)=1$ for the cyclotomic polynomial. This elementary identity follows by evaluating
$(X^m-1)/(X-1)=\prod_{d\mid m,\,d>1}\Phi_d(X)$ at $X=1$ and inducting, since $\Phi_{p^k}(1)=p$.
Thus $1-\zeta^{2j}$ is a unit. The extension $F(\zeta)/F$ is unramified at finite places, as the
minimal polynomial of $\zeta$ over $F$ has unit discriminant.

At an embedding $\iota:E\hookrightarrow\C$ we take the determinant-one norm
\begin{equation}\label{eq:metric}
 x\longmapsto |\det(\iota Q_1)|^{1/2}
             \big\|x(\iota Q_1)^{-1}\big\|_2.
\end{equation}
This metric is compatible with complex conjugation, and the determinants in \eqref{eq:metric} have
mean logarithm zero by the product formula. For every $N$th root of unity $\omega$ each line
$[L_1(\omega)]$ is fixed by conjugation, hence defined over $F$, and all such lines have height
$\frac12\log2$.

\section{Marks and frequencies}\label{sec:marks}
Use the placement
\[
 U^N=-a/b,\qquad U^N-1=-c/b.
\]
It measures $c$ itself, and $|U|\le1$ at every infinite place since $a\le b$.
For $j\in J_N$ and $i\ge0$, set $e_i=2i+1$ and
\begin{align*}
 A_{j,i,k}&=\binom{i}{k}
 \prod_{r=i-k+1}^{i}(Nr-j)\prod_{r=k+1}^{i}(Nr+j),\\
 P_{j,i}(T)&=\sum_{k=0}^i A_{j,i,k}T^k,\qquad
 Q^*_{j,i}(T)=T^iP_{j,i}(1/T),
\end{align*}
where empty products are taken to be $1$. We use the row
\[
 \lambda_{j,i}=(U^jP_{j,i}(U^N),Q^*_{j,i}(U^N))Q_j .
\]
In particular $\lambda_{j,0}=L_j(U^j)$.

\begin{lemma}\label{lem:poly}
The polynomial $Z^jP_{j,i}(Z^N)-Q^*_{j,i}(Z^N)$ has vanishing order exactly
$2i+1$ at $Z=1$. The two coefficient polynomials $P_{j,i}(T)$ and $Q^*_{j,i}(T)$ are relatively
prime. Moreover $\sum_{k=0}^i A_{j,i,k}\le (2N(i+1))^i$.
\end{lemma}
\begin{proof}
Take the $2i+2$ distinct nodes $\mathcal D=\{Nk,Nk+j:0\le k\le i\}$.
Write $b_\lambda=\prod_{\mu\in\mathcal D,\,\mu\ne\lambda}(\lambda-\mu)^{-1}$.
Lagrange interpolation gives $\sum_{\lambda\in\mathcal D} b_\lambda f(\lambda)=0$ for
$\deg f\le 2i$, and gives $1$ for any monic polynomial of degree $2i+1$. Reflection about
$(Ni+j)/2$ negates $b_\lambda$. The successive ratios along the nodes $Nk+j$ are
\[
 \frac{b_{N(k+1)+j}}{b_{Nk+j}}
 =\frac{(i-k)(N(i-k)-j)}{(k+1)(N(k+1)+j)}
 =\frac{A_{j,i,k+1}}{A_{j,i,k}}.
\]
Applying interpolation to the falling factorials proves the order assertion. A common factor cannot
vanish at $1$ by positivity of the coefficients. After cancellation, a nonzero polynomial supported
on at most $2i$ of the nodes would still vanish to order $2i+1$ at $Z=1$; the invertibility of the
falling-factorial evaluation matrix at distinct nodes rules this out. Finally, each product of $i$
factors is at most $(N(i+1))^i$, and summing $\binom{i}{k}$ gives the coefficient-sum bound.
\end{proof}

\subsection{The order profile}
Let $L=N^3/12$, $Z_*=N(L+1)$, and $\dm=\dd z/z^2$. At the real embedding $\sigma_j$ of $F$ defined
by $\zeta\mapsto\zeta^j$ on an extension, use the intervals
\[
 I_{j,i}=[Ni+j,N(i+1)-j),\qquad 0\le i\le L,
\]
each with mark $[\lambda_{j,i}]$ and order $1$. Inside $I_{1,0}$ raise the order to $2$ on
\[
 B=[N/2-1,N/2+1),\qquad T=\mu(B)=\frac{8}{N^2-4}.
\]
Set all other orders to zero. Write $n_j$ for the resulting profile, and define the
\emph{unnormalized} quantities
\begin{align*}
 M&=\sum_{j\in J_N}\int n_j\dm,\qquad
 d=\sum_{j\in J_N}\sum_{i=0}^L(i+j/N)\int_{I_{j,i}}n_j\dm,\\
 A&=\sum_{j\in J_N}\sum_{i=0}^L\int_{I_{j,i}}
 n_j(z)\min(z/N,e_i-z/N)\dm-\frac{g\log2}{N}.
\end{align*}
Thus $M\le\sum_{j\in J_N}1/j+T\le1+\frac12\log(N/2)+T\le\log N$, using the odd integers below $N/2$
to bound the harmonic sum.

\subsection{Height terms}
At an automorphism $\tau$ of $E$ above $\sigma_j$ choose the pulled-back mark
$\tau^{-1}[\lambda_{j,i}]$ in the comparison. After pullback, $Q_j$ becomes $Q_1$ or $Q_1$ with
exchanged rows. Hence \eqref{eq:metric} and Lemma~\ref{lem:poly} give an archimedean upper bound
$\frac12\log2+i\log(2Z_*)$, after averaging over embeddings. At finite places where $v(U)<0$ we
multiply the row by $U^{-(Ni+j)}$ to work in integral coordinates. These scalings account for
$(i+j/N)\log b$ in the height, bounded by $(i+j/N)H$. For $i>0$ the order is $1$, so the
contribution of a common factor of the integral row can be moved from the right side of the
comparison to the first pivot, exactly as in \cite[\S5]{J}. At $i=0$ the integral row is primitive.
Thus the total height contribution with integral pivots is at most
\begin{equation}\label{eq:height}
 dH+C_\infty,\qquad
 C_\infty\le\tfrac12M\log2+\frac gN\log(2Z_*)\log(L+1).
\end{equation}
Here we used $\mu(I_{j,i})\le 1/(Ni(i+1))$ for $i\ge1$ and $\sum_{i=1}^L1/(i+1)\le\log(L+1)$.

\section{An exact cancellation and its finite error}\label{sec:sum}
The point of including every real embedding of $F$ is the following identity.

\begin{lemma}\label{lem:sum}
With the profiles of Section~\ref{sec:marks},
\[
 \left(\frac12-\frac{8}{5N}\right)T\le A-d\le T/2,\qquad
 0<A\le\log N .
\]
\end{lemma}

\begin{proof}
First consider only the single layers. With $\alpha=j/N$, the surplus on $I_{j,i}$ before charging
the flags is
\begin{align*}
 &\int_{I_{j,i}}\left(\min(z/N,2i+1-z/N)-i-\alpha\right)\dm\\
 &\hspace{22mm}=\frac1N\log
       \frac{(i+1/2)^2}{(i+\alpha)(i+1-\alpha)}.
\end{align*}
This follows by splitting the integral at $N(i+1/2)$. The product of the displayed ratios over all
$i\ge0$ is $1/\sin(\pi\alpha)$ by the Euler product for $\cos(\pi(1/2-\alpha))$. Moreover,
\[
 \prod_{j\in J_N}2\sin(\pi j/N)=\sqrt{\Phi_N(1)}=1,
\]
since $N$ has at least two distinct prime factors. Consequently the infinite sum of single-layer
surpluses equals $g\log2/N$ identically, cancelling the flag charge in $A$. We only use a finite
test in the spectral comparison; its missing tail is nonnegative and at most
\[
 \frac gN\sum_{i>L}\frac1{4i(i+1)}
 \le\frac1{24(L+1)}\le\frac1{2N^3}\le\frac{T}{16N},
\]
using $\log(1+x)\le x$ and $(i+\alpha)(i+1-\alpha)\ge i(i+1)$.

Let $\overline v$ be the mean of $|z-N/2|$ on $B$ with respect to the probability measure $\dm/T$.
With $b_*=N/2$ the density on $[0,1]$ before normalization is $(b_*-v)^{-2}+(b_*+v)^{-2}$. This is
increasing in $v$, so its normalized mean is at least $1/2$. For an upper bound, replacing the
density in the numerator by its largest value on $[0,1]$ gives
\begin{equation}\label{eq:mean}
 \frac12\le\overline v\le
 \frac{b_*^2+1}{2(b_*^2-1)}\le\frac{37}{70}.
\end{equation}
The extra layer on $B$ contributes $T(1/2-(1+\overline v)/N)$ to $A-d$. Since
$1+37/70+1/16<8/5$, this proves both bounds on $A-d$.

Finally, the single-layer part of $d$ on $I_{j,i}$ is $(1-2\alpha)/(N(i+1-\alpha))$. Its $i=0$ term
is at most $1/N$, and the sum for $1\le i\le L$ is at most $\log(2L+1)/N$ by the integral test.
Thus $A\le (1+\log(2L+1))/6+T/N+T/2\le\log N$.
\end{proof}

\section{Weights and local lower bounds}\label{sec:local}
Write $\ell_p=v_p(N)$ and $m_p=v_p(c)$, and set
\[
 t_p=\begin{cases}
 m_p & p\nmid N,\\
 m_p-\ell_p & p\mid N,\quad m_p\ge\ell_p+2,\\
 0&\text{otherwise},
 \end{cases}
 \qquad w_v=2t_p/N\quad(v\mid p).
\]
We have $\sum_p t_p\log p\ge H-2\log N$. Whenever $w_v>0$ there is an $N$th root of unity $\omega$
with $v(U-\omega)=t_p$ and $U/\omega\in\Q_p$. For $p\nmid N$ this follows from Hensel lifting at
$1$. For $p\mid N$ we apply the $p$-adic logarithm to $-a/b\equiv1\pmod{p^{m_p}}$, divide by $N$,
and exponentiate; the valuation after division is at least $2$. Take the flag $[L_1(\omega)]$ at
$v$; its image under $\sigma_j$ is $[L_j(\omega^j)]$.

\subsection{Mass on one line}
The wedge product of $[L_1(U)]$ with a fixed flag is nonzero, since $U^N\ne1$. As in
\cite[Lemma~5.2]{J}, the sum of contact depths for that flag, weighted by $n_v\log p$, is at most
$H/N+\log2$. The total flag mass is at least $2(H-2\log N)/N$. Any one line receives at most
$2(H/N+\log2)/N$ from the flags and at most $M/g$ from the marks. Thus stability holds as soon as
\begin{equation}\label{eq:stability}
 (1-2/N)H>2\log N+2\log2+NM/(2g).
\end{equation}
It suffices that $H\ge2N\log N$, since $N\ge12$, $g\ge2$, and $M\le\log N$. If $H<2N\log N$, then
inequality \eqref{eq:main} is immediate from its additive term. We may therefore assume stability.

\subsection{The single layers}
Processing a slot after other slots only restricts the kernel used in its pivot computation; we
discard every such improvement in this section. The integral determinant of $\lambda_{j,i}$ against
the flag at positive weight has valuation at least $e_it_p$, by Lemma~\ref{lem:poly} applied to
$Z=U/\omega$ and the identity $\omega^N=1$. In a flag basis the first coordinate is integral, so
the first-layer pivot is at least
\[
 \min(zw_v/2,e_it_p-zw_v/2)
 = t_p\min(z/N,e_i-z/N).
\]
At zero weight integrality alone gives $0$ as a lower bound. After multiplying the
coefficient-field inequality by $g$, the flag charge at $v$ becomes $g w_v(\log2)/2$ in units of
$\log p$, which accounts for the subtraction in $A$.

\subsection{Only the main mark needs a second layer}
We recall the two-layer bound with the relevant valuation conventions. At the high slot let $\eta$
generate the evaluation kernel in the local component of $W(\OO_{\C_p^\flat})\otimes\OO_F$. If the
affine flag coordinate $y$ has valuation $t$ and its lift has coefficients of orders $0$ and $1$ in
$T_t\SR$ and $T_{t-1}\SR$, then the total of the first two pivots at $x=zw_v$ is at least
\[
 I_2\ge\min(x,2t-x,t-1).
\]
Here $T_s$ denotes a bracket of valuation $s$ and $\SR$ denotes the local ring. For $x\le t$ this
follows by eliminating the first entry in the layer-$0$ row $(T_{x/2},T_{-x/2}\widetilde y)$ as in
\cite[Lemma~4.1]{J}. For $x\ge t$ we swap the columns and use the reciprocal coordinate, whose
linear bound is $-t-1$, adding $t$ per layer. At zero weight with integral coordinates and
first-derivative bound $d_1$, the total is at least $\min(0,d_1)$.

For positive weight the main affine coordinate at $j=1$ has the form $p^{t_p}$ times a unit in an
unramified extension of the local coefficient field, because $U/\omega\in\Q_p$ and $F(\zeta)/F$ is
unramified at finite places. The flag basis can be chosen integrally with determinant a unit, and
the unit has an integral lift on the local component by unramified base change. Expanding
$p=\langle p\rangle+\xi$ with $\xi\in\eta\SR$ gives the linear bound $t_p-1$. The constant term may
be chosen equal to the bracket of the value by absorbing the difference into the linear term, since
division by $\eta$ on a vanishing element preserves $T_{t_p}\SR$.

For $z\in B$ put $v_0=|z-N/2|$ and $t=t_p\ge1$. The loss relative to two copies of the first-layer
lower bound is at most
\[
 (1-2t v_0/N)_+\le 1-2v_0/N .
\]
Its integral over $B$ is at most $(1-1/N)T$ by the lower bound in \eqref{eq:mean}.

At zero weight use the chart $V=U$ or $1/U$ with $v(V)=k/N\ge0$. The chart change at $j=1$ is
integral and invertible over an unramified extension, so it preserves the zero-weight calculation.
Write $V^N=p^k v_1$ with $v_1\in\Z_p^\times$. The coefficient of $\eta$ in
$\widetilde{V^N}/\langle V^N\rangle$ lies in $T_{-1}\SR$ for $k>0$ and in $\SR$ for $k=0$; indeed,
expand $(1+\xi/\langle p\rangle)^k$ and use the integral lift of $v_1$ relative to its bracket.
Extracting the $N$th root to first order lowers the linear bound by $\ell_p$. Therefore we may take
\[
 d_1=k/N-1-\ell_p \quad(k>0),\qquad d_1=-\ell_p\quad(k=0).
\]
This uses only the linear coefficient. If $k>0$ then $p\mid ab$. If $k=0$ the cost at zero weight
is at most $\ell_p T$, even when $p\nmid abc$. Combining the cases, the total loss from the second
layer at $v\mid p$ in units of $\log p$ is at most $T\bigl((1-1/N)\one_{p\mid abc}+\ell_p\bigr)$.

\subsection{The inequality before bounding the costs}
The independent-order theorem in \cite{H} applies with order $n_j$ above $\sigma_j$. Every complex
conjugation fixes $F$, so the envelope can be taken to be the order itself, reflection stays within
the same embedding, and the clipping correction vanishes. We take the mark fixed on each indicated
interval, using a common class on subdivisions of that interval. By the coefficient-field formula
\cite[(10.7)]{H}, after multiplying by $g$ the preceding lower bounds give
\begin{equation}\label{eq:before}
 A(H-2\log N)-T\bigl((1-1/N)\log R+\log N\bigr)
 \le dH+C_\infty+\mathcal C ,
\end{equation}
where $\mathcal C$ is the sum of the direct, reflected, scalar contact, and different terms in the
same normalization. We now bound each of them uniformly in $N$.

\section{A uniform cost estimate}\label{sec:cost}
Set $D_F=g^{-1}\log|\operatorname{disc}F|$. The inequality $D_F\le\log N$ follows from the tower
formula for discriminants, since the discriminant of $\Z[\zeta]$ divides $N^{\varphi(N)}$ in
absolute value (as seen by taking the norm of
$\Phi_N'(\zeta)\prod_{d\mid N,\,d<N}\Phi_d(\zeta)=N\zeta^{N-1}$).

\subsection{The archimedean energy}
In reciprocal frequency $x=1/z$, all intervals lie in $[1/Z_*,1]$. Within one embedding consider
the intervals of constant mark and order. An interval $I=[l,r]$ has length $s=r-l\ge Z_*^{-2}$,
since all frequency endpoints are positive integers at most $Z_*$. Let $b_I\in\{1,2\}$ be its
order. With $f(x)=x\log x$, the diagonal contribution to the direct term is
\[
 \frac{b_I^2}{2}\bigl(f(r)-f(l)-f(s)-(\gamma+\log(2\pi))s\bigr)
 \le b_I s(1-\log s).
\]
For distinct intervals we bound the absolute value of the interaction by $b_I b_{I'}/2$ times the
double integral of $1/|x-y|$, counting each unordered pair once (the sign depends only on the mark
class, by the energy formula in \cite{H}). For a fixed interval $I$,
\[
 \int_I\int_{[0,1]\setminus I}\frac{\dd y\dd x}{|x-y|}
 \le\int_l^r\bigl(-\log(x-l)-\log(r-x)\bigr)\dd x
 =2s(1-\log s).
\]
Since $b_{I'}\le2$, summing and halving for unordered pairs bounds the off-diagonal direct term by
another $\sum b_I s(1-\log s)$. The reflected term uses the kernel $1/(4(x+y))$ on ordered pairs
and is at most $M\log(1+Z_*)/2$, since the inner order is at most $2$. After the overall factor
$1/2$ in the comparison, the archimedean energy is at most
\begin{equation}\label{eq:archcost}
 M\left(1+2\log Z_*+\tfrac14\log(1+Z_*)\right).
\end{equation}

\subsection{Finite contacts and the different}
Fix a place over $p$, and let $e$ denote the ramification index of $F$ there. At two distinct
frequencies $z,qz$ with $q=p^k$, $k\ge1$, each lower embedding has at most $e$ higher embeddings on
its component, by the component description of \cite[\S10]{H}: a place and a residue embedding at
the higher slot are specified by the place and Frobenius shift at the lower slot. Each lift of
these data has contact $1/e$, integrated at the higher frequency in units of $\log p$. Thus the
total pair sum at this shift is at most $2M/q$ in those units, since $n_j\le2$ and
$\dm(qz)=\dm(z)/q$. Only $q\le Z_*$ is needed. Counting prime powers in $Z_*!$ gives
\[
 \sum_{p^k\le Z_*}\frac{\log p}{p^k}
 \le\frac{2}{Z_*}\log(Z_*!)\le2\log Z_*.
\]
With the factor $1/2$, the unequal-frequency cost is at most $2M\log Z_*$.

At equal frequencies, for each embedding the sum of its contacts with the other embeddings on the
same component is the valuation of the local different. Indeed, the contacts are the valuations of
differences of conjugate uniformizers over the unramified part; their product, up to sign, is the
derivative of the uniformizer's Eisenstein polynomial at the chosen root, and the local integers
are generated by that root over the unramified integers. Summing over places gives $D_F$ for each
fixed embedding. Bounding the other order by $2$ and counting unordered pairs once gives at most
$M D_F$ before the comparison's factor $1/2$. The separate different term is
$D_F\sum_{j\in J_N}\int n_j^2\dm/4\le M D_F/2$. Combining these bounds with \eqref{eq:archcost}
yields
\begin{equation}\label{eq:cost}
 \mathcal C\le
 M\left(1+4\log Z_*+\tfrac14\log(1+Z_*)+\log N\right).
\end{equation}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Write $s=\log N$. We have $s\ge\log12$, $M\le s$, $A\le s$, $T\le2/35$, $\log Z_*\le4s$, and
$\log(L+1)\le3s$. Inequalities \eqref{eq:height} and \eqref{eq:cost} imply
\begin{align*}
 C_\infty&\le\tfrac12s\log2+\tfrac16(4s+\log2)3s
          \le 2.3s^2,\\
 \mathcal C&\le s(1+18s+\tfrac14\log2)\le18.5s^2,\\
 (2A+T)s&\le2.1s^2.
\end{align*}
Their sum is at most $24s^2$. Inserting this into \eqref{eq:before} and using Lemma~\ref{lem:sum}
gives
\[
 T\left(\frac12-\frac{8}{5N}\right)H
 \le T(1-1/N)\log R+24s^2 .
\]
Dividing by $T=8/(N^2-4)$ yields \eqref{eq:main}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:eps}]
The choice of $N$ ensures $5N-16\ge22/\varepsilon$. For the second assertion, substituting the
contrary assumption $\log R\le H/K$ into \eqref{eq:main} contradicts \eqref{eq:cutoff}.
\end{proof}

\subsection*{Numerical examples}
For each row of Table~\ref{tab:uniform}, the conclusion $c<R^K$ holds whenever $\log_2 c$ is at
least the listed integer. These are sufficient cutoffs obtained from \eqref{eq:cutoff} alone and
are deliberately conservative for small $N$. The script \prg{check.py} rounds the right side of
\eqref{eq:cutoff} upward using a rational enclosure of the logarithm, verifies the scalar
inequalities above, and samples the polynomial identity of Lemma~\ref{lem:poly} at $280$ choices of
parameters (the proof of Lemma~\ref{lem:poly} applies to every index independently of these
samples).

\begin{table}[ht]
\centering
\caption{Sufficient height thresholds for $c<R^K$ from Corollary~\ref{cor:eps} alone.}
\label{tab:uniform}
\begin{tabular}{@{}rrr@{}}
\toprule
$K$ & $N$ & Sufficient lower bound on $\log_2 c$\\
\midrule
2.5   & 24    & 500\,086\\
2.25  & 36    & 3\,061\,323\\
2.1   & 72    & 49\,999\,580\\
2.05  & 132   & 476\,880\,736\\
2.01  & 636   & 96\,738\,885\,800\\
2.001 & 6\,384 & 174\,651\,670\,639\,040\\
\bottomrule
\end{tabular}
\end{table}

\section{Shorter cutoffs from a finite choice of bands}\label{sec:short}

When $N$ and the truncation index $L$ are fixed for a target exponent $K$, one can tighten the
fixed terms substantially. In this section we give a second calculation with sharper constants,
adding one more layer on the main mark, averaging two placements, dividing out a primitive
factorial factor from the Pad\'e coefficients, and incorporating a family of cross-embedding
Frobenius congruences. This section is independent of Table~\ref{tab:uniform} and retains the
field, metric, and polynomial arguments of Sections~\ref{sec:intro}--\ref{sec:marks}.

\begin{theorem}\label{thm:short}
For each row of Table~\ref{tab:short}, the pure inequality $c<R^K$ holds whenever $\log_2 c$ is at
least the entry in the last column.
\end{theorem}

\begin{table}[ht]
\centering
\caption{Refined height thresholds for $c<R^K$ from the three-layer finite-band profiles of Section~\ref{sec:short}.}
\label{tab:short}
\begin{tabular}{@{}rrrrrr@{}}
\toprule
$K$ & $N$ & $L$ & $w$ & $v$ & Sufficient $\log_2 c$\\
\midrule
2.6  & 30  & 30         & 2.8 & 2.3 & 3\,303\\
2.5  & 30  & 48         & 2.4 & 2.0 & 4\,900\\
2.4  & 30  & 80         & 1.9 & 1.5 & 8\,369\\
2.3  & 30  & 200        & 1.4 & 1.0 & 18\,061\\
2.25 & 30  & 300        & 1.1 & 0.7 & 31\,826\\
2.2  & 42  & 750        & 1.4 & 0.9 & 67\,830\\
2.15 & 60  & 1\,500     & 1.6 & 1.1 & 163\,903\\
2.1  & 90  & 5\,000     & 1.6 & 1.1 & 608\,396\\
2.05 & 210 & 40\,000    & 2.0 & 1.6 & 9\,703\,739\\
2.02 & 420 & 640\,000   & 1.6 & 1.1 & 198\,980\,713\\
2.01 & 840 & 5\,000\,000 & 1.6 & 1.1 & 2\,015\,921\,232\\
\bottomrule
\end{tabular}
\end{table}

Take $6\mid N$, $N\ge12$, such that $N/2$ is divisible by at least two distinct primes, and choose
an integer $L\ge1$. These conditions preserve the unit-determinant argument and the cyclotomic
product identity. Put $b_*=N/2$, $Z_*=N(L+1)$, and
\[
 B_y=[b_*-y,b_*+y),\qquad T_y=\mu(B_y)=\frac{2y}{b_*^2-y^2}.
\]
Choose $1\le w\le b_*/3$ and $0<v<w$. Add one layer on $B_w$ and one more layer on $B_v$, both on
the main mark above $j=1$, and set $S=T_w+T_v$. We average the two placements $U^N=a/c$ and
$U^N=-a/b$, measuring $b$ and $c$, respectively.

\subsection{Slopes and the correction for bad primes}
Define
\begin{align*}
 \alpha_j&=j/N,\quad \eta_j=1-2\alpha_j,\quad
 M_j=\frac1j-\frac1{N-j}+\frac{\eta_j}{N}\frac{L}{L+1},
 \qquad M_*=\sum_j M_j+S,\\
 d_*&=\frac{S}{N}+\sum_j\left[
 \alpha_j\left(\frac1j-\frac1{N-j}\right)
 +\frac{\eta_j}{N}\log\frac{L+1-\alpha_j}{1-\alpha_j}\right],\\
 B(y)&=\frac1N\left[(b_*-y-1)T_y+
             \log\frac{b_*^2}{b_*^2-y^2}\right],\\
 \Delta&=B(w)+B(v)-
 \frac{\sum_j(1/2-\alpha_j)^2}{N(L+1)},\qquad
 A_*=d_*+B(w)+B(v),
\end{align*}
where sums indexed by $j$ range over $J_N$. Indeed, for $i\ge1$ the measure of the $i$th band at
$j$ is at most $\eta_j/(Ni(i+1))$ and its contribution to $d$ is $\eta_j/(N(i+1-\alpha_j))$; the
first bound telescopes and the second is summed by the integral test. The calculation of
Lemma~\ref{lem:sum} gives the two extra terms $B(y)$ by splitting at $b_*$, and bounds the omitted
tails by the displayed error. Thus the mass is at most $M_*$, the height coefficient is at most
$d_*$, and $A-d\ge\Delta$ with $A\le A_*$ for the new profiles.

Write $m$ for the measured valuation. For $p\mid N$ we may take $t=m-\ell_p$ whenever $m>\ell_p$,
using zero weight otherwise. For odd $p$ the $p$-adic logarithm and exponential already work at
depth $1$. At $p=2$ and $m=\ell_2+1$, first extract a $2^{\ell_2-1}$th root of the measured ratio
near $1$; it has depth $2$. A square root of an element $z$ of depth $2$ exists over an unramified
extension, since $(1-\sqrt z)/2$ satisfies an integral quadratic equation with odd derivative. This
square root has depth $1$, and taking an odd root near $1$ preserves that depth. Hence the
integral-unit argument of Section~\ref{sec:local} applies in this case as well. By coprimality of
$b$ and $c$, the two placements together lose at most $\log N$ in measured depth, while
$\log b+\log c\ge 2H-\log 2$. The stability test for either placement is
\[
 (1-2/N)H>3\log2+\log N+ N M_*/(2g).
\]

At positive weight the main mark has affine coordinate $p^t$ times a unit in an unramified
extension of the local base field, so its first two coefficient bounds are $t-1$ and $t-2$ by
expanding $p=\langle p\rangle+\xi$, where $\xi$ is an integral multiple of the local parameter.
The three-layer test \cite[Lemma~4.1 and Proposition~4.2]{J} gives
$I_3\ge\min(3q_*,q_*+t-2)$ with $q_*=\min(zt/N,t-zt/N)$; this local elimination uses only the
parameter and the bracket-division property, so the proof carries over unchanged to the present
coefficient field. Thus the loss relative to $3q_*$ is bounded by $(2-2t|z-b_*|/N)_+$, which is at
most $(1-2|z-b_*|/N)+1$. On $B_w$ the mean of $|z-b_*|$ is at least $w/2\ge1/2$.

For zero weight with $v_p(V)=k/N>0$ in the integral chart, the second coefficient has lower bound
$k/N-2-2\ell_p-\one_{p=2}$. Indeed, to second order in $\xi$, the relative coefficients of $V^N$
have bounds $-1$ and $-2$. In extracting the $N$th root, the linear coefficient loses $\ell_p$, and
the quadratic terms incur losses of at most $2+2\ell_p+\one_{p=2}$, including the variation of
$1/N$ in the linear term, which costs at most $1+\ell_p$ before multiplication by the first
relative coefficient. Substituting $\xi$ as an integral multiple of the local parameter preserves
the bounds, since the second bound is weaker. For $k=0$ the relative coefficients of $V^N$ are
integral; at a ramified prime the resulting lower bounds are $-\ell_p$ and
$-2\ell_p-\one_{p=2}$ (using $\ell_p\ge1$), while at an unramified prime away from $N$ the unit
root itself has integral jets. These agree with the estimates obtained from the wild-root expansion
of \cite[Lemma~4.5]{J} using only a nonnegative lower bound for its parameter correction. By
\cite[Lemma~4.1]{J}, the isolated zero-weight three-layer total is at least $\min(0,2d_1,d_2)$ for
linear and quadratic bounds $d_1,d_2$. Combining this with the two-layer estimate, the total loss
on the center bands in either placement is at most
\[
 W\log R+S\log N+T_v\log 2,\qquad
 W=(1-1/N)T_w+T_v .
\]

\subsection{Primitive coefficients and height}
We may divide all coefficients at index $i$ by the part of $i!$ coprime to $N$. Indeed, for
$p\nmid N$ a block of $r$ consecutive factors in either arithmetic progression contains at least
$\lfloor r/p^s\rfloor$ multiples of each $p^s$, and the binomial factor in $A_{j,i,k}$ accounts
for the remainder of $v_p(i!)$. By the binomial convolution identity,
\[
 \frac1{i! N^i}\sum_{k=0}^i A_{j,i,k}
 =\sum_{k=0}^i\binom{i-\alpha_j}{k}\binom{i+\alpha_j}{i-k}
 =\binom{2i}{i}.
\]
Write $P_N=\sum_{p\mid N}\log p/(p-1)$. The sum of coefficients after the indicated division is at
most $(4N\exp(P_N))^i$. Hence we may take as an upper bound on the archimedean part of the heights
\begin{equation}\label{eq:minorheight}
 C_\infty'=\frac{M_*\log2}{2}
 +\frac{\sum_j\eta_j}{N}\log(L+1)
 \min\!\left(\log(2N)+\tfrac12\log(L+1),\ \log(4N)+P_N\right),
\end{equation}
where the first option follows by integrating the decreasing function $\log(2Nx)/x$ from $1$ to
$L+1$ and applying Lemma~\ref{lem:poly}.

\subsection{A uniform prime bonus}\label{sec:newbonus}
For any prime $p\nmid N$, choose integers $i_0,j$ such that $p=Ni_0\pm j$ with $j\in J_N$. Set
\[
 i_1=\min\bigl(L,(p-3)/2\bigr)
\]
and discard $p$ if $i_1<i_0$. Every high frequency $z\in I_{j,i}$ with $i_0\le i\le i_1$ satisfies
$p\le z\le N(p-1)/2$ and $z/p\in[1,N-1)$. The slot at $z$ over $\sigma_j$ lies on the component of
the first embedding at $z/p$ and has order $1$ (if $j=1$, then $i_0\ge1$).

Let $\epsilon\in\{\pm1\}$ be the sign for which $p\equiv\epsilon j\pmod N$. The polynomials of this
slot satisfy
\begin{equation}\label{eq:primecong}
 Z^j P_{j,i}(Z^N)\equiv Z^{\epsilon p}Q^*_{j,i}(Z^N)\pmod p .
\end{equation}
To see this, consider the nodes in Lemma~\ref{lem:poly} modulo $p$. Nodes within either progression
remain distinct. A collision between progressions occurs for a pair whose difference is
$\epsilon p$, since $i_0\le i$. All other collisions have the same signed difference, because
$2i<p$ and the index difference is determined modulo $p$. The number of distinct residues is at
most $2i+1$. The first $2i+1$ vanishing Taylor coefficients give a Vandermonde system in the sums
of signed coefficients on these residues; it is nonsingular on the distinct residues using as many
equations as residues. Thus the sums vanish modulo $p$, proving \eqref{eq:primecong}. The
preceding division by the part of $i!$ coprime to $N$ divides by a unit at such $p$, since $i<p$.

Modulo $p$, the integral high row is consequently a scalar multiple of the coordinatewise $p$th
power of the main row at $z/p$. When $\epsilon=-1$ the two split coordinates are exchanged by
Frobenius, and the apparent negative exponent cancels by \eqref{eq:primecong}; for nonintegral $U$
we work with the reciprocal row in both places. At zero weight, the low first kernel gives a gain
of at least $1$ at the high integral row. At positive weight $t=m$, the non-flag contact is at
least $e_i m+1$, since $p>e_i$ and the Taylor coefficient of order $e_i$ vanishes modulo $p$ by
\eqref{eq:primecong}, while the low kernel gives at least $\min(1,pm-2zm/N)=1$ on the first input
at the high slot. This yields the same bonus of $1$ at positive weight by the integral-row argument
of \cite[Lemma~5.3]{J}. We process slots in increasing frequency order; at a given prime only one
low slot is used per high slot.

In the computation we take these bonuses only for $p\le500\,000$. The amount $\mathcal B_*$ used is
a lower bound on $\sum_p(\log p)\sum_{i=i_0}^{i_1}\mu(I_{j,i})$ over eligible primes, using the
exact first measure and, for the remaining indices, the telescoping bound
\[
 \mu(I_{j,i})\ge
 \frac{\eta_j}{N(i+1/2)(i+3/2)} .
\]

\subsection{A sharper energy bound}
Set $\kappa_0=2.415$, a lower bound on $\gamma+\log(2\pi)$ as in \cite[\S3]{J}. As above take
$f(x)=x\log x$ with $f(0)=0$. In reciprocal coordinates define
\[
 D(l,h)=f(h)-f(l)-f(h-l),\qquad
 J(l,h;s)=f(h)-f(l)-f(h-s)+f(l-s).
\]
At embedding $j$, partition the main band in reciprocal coordinates into intervals $I=[l,h]$ of
constant order $r_I$, listed in increasing reciprocal order, and set $t_j=1/(N+j)$. Summing the
expression
\begin{align*}
 &\frac12\sum_I r_I^2\bigl(D(l,h)-\kappa_0(h-l)\bigr)
      +\frac12\sum_I r_I J(l,h;t_j)\\
 &\quad-\frac12\sum_{I'=[l',h']<I=[l,h]}
       r_I r_{I'}\bigl(J(l,h;h')-J(l,h;l')\bigr)
 +\frac{\eta_j}{N}\left(1-\frac{\kappa_0}{2}
                         +\frac75-\log\eta_j\right)
\end{align*}
over all $j\in J_N$ yields an upper bound $C'$ on the direct energy. Indeed, the main intervals
carry identical marks, giving the minus sign for their mutual interactions, while all auxiliary
intervals lie in $[0,t_j]$, yielding the second term by integration. For the last term, charge each
auxiliary interval its diagonal and its interactions with all auxiliary intervals to its left: on
$[l,h]$ their combined upper bound is $D(l,h)-\kappa_0(h-l)/2$, since $J(l,h;l)=D(l,h)$. Moreover,
$D(l,h)\le(h-l)(1+\log(h/(h-l)))$ and $h/(h-l)\le(i+1)/\eta_j$. Extending this positive majorant to
all $i\ge1$ using the measure bound above and the estimate
\[
 \sum_{i\ge1}\frac{\log(i+1)}{i(i+1)}
 \le\log2+\sum_{i\ge2}\frac1{i^2}<\frac75
\]
proves the claim by summation by parts.

For the reflected energy, expanding into the order-one support and the two extra layers gives the
upper bound
\[
 D'=\frac{\log2}{2}\sum_{j\in J_N}\frac1j
 +\frac S2\log(1+b_*+w)+\frac{S^2(b_*+w)}8,
\]
since the underlying order-one support lies in $[0,1/j]$ and every point on an extra layer has
reciprocal coordinate at least $1/(b_*+w)$.

The normalized logarithmic discriminant $D_F$ is at most $\log N-P_N$. For completeness, in the
norm computation for $\Phi_N'(\zeta)$ write
$\Phi_N(X)=\prod_{d\mid N}(X^{N/d}-1)^{\mu_{\rm M}(d)}$ with the M\"obius function $\mu_{\rm M}$.
At $\zeta$, the nontrivial factors whose norms differ from $1$ and whose M\"obius exponent is
nonzero occur at primes $d=p\mid N$, with exponent $-1$ and normalized logarithmic norm
$\log p/(p-1)$; the asserted bound follows by the tower formula. At equal frequencies we bound
twice a product of orders by the sum of their squares. Together with the contribution of the
different in \cite[(10.7)]{H}, the equal-frequency cost is at most
\[
 C_{\rm eq}=\tfrac12(\log N-P_N)(M_*+2T_w+4T_v).
\]

\subsection{The unequal frequencies}
Let $C_{\rm sh}$ denote an upper bound on the unequal-frequency pair sum before the overall
division by $2$. For $q=p^a$ ($a\ge1$), the order-one component at the high frequency costs at most
$M_*/q$ before multiplication by $\log p$. If the high slot lies on an extra layer, then
$q\le b_*+w$ and the low order is at most $1$, since $(b_*+w)/2\le b_*-w$. Thus we can use
\begin{equation}\label{eq:crudeq}
 C_{\rm sh}=M_*(\log Z_*+1)+2S(b_*+w)\log2 .
\end{equation}
In fact $\psi(x)=\sum_{p^a\le x}\log p\le 2x\log 2$: for integers $t\ge2$, the difference
$\psi(t)-\psi(\lceil t/2\rceil)$ is bounded by $\log\binom{t}{\lfloor t/2\rfloor}\le(t-1)\log2$, so
induction gives the claim. The identity for $\log(Z_*!)$ then yields
\[
 \sum_{q\le Z_*}\frac{\log p}{q}
 \le\frac{\log(Z_* !)+\psi(Z_*)}{Z_*}\le\log Z_*+1,
\]
using $\log(t!)\le t\log t-t+1+\log t$ and $Z_*\ge24$.

For $Z_*\le500\,000$ the script sums individual upper bounds over all $q\le Z_*$. If $p\mid N$ we
use $M_*/q+S\one_{q\le b_*+w}$. For $p\nmid N$, a lower slot at $j$ is paired with the unique
higher embedding $j'\in J_N$ determined by $qj=Ni\pm j'$. If $j'=1$ then $qj\ge N-1$, so a high
extra layer cannot occur. Accounting for the extra layers at low frequency by $S/q$ in total, for
each $j$ the remaining upper bound is
\[
 \min\left\{\frac{M_j}{q},\
 \begin{cases}
 M_{j'}&i=0,\\[1mm]
 \dfrac{\eta_{j'}}{N}\left(\dfrac1i-\dfrac1{L+1}\right)
      &1\le i\le L,\\[2mm]
 0&i>L .
 \end{cases}\right\}.
\]
Indeed, the lower order-one support starts at $j$, while the part of the higher order-one support
above $qj$ starts no earlier than index $i$, since the interval of index $i-1$ ends at $Ni-j'$.
This proves the second bound by telescoping, and the first follows by changing variables to the
lower slot. Multiplying the sum for a given $q$ by $\log p$ and summing over $q\le Z_*$ gives the
sharper $C_{\rm sh}$.

\begin{proof}[Proof of Theorem~\ref{thm:short}]
The preceding accounting yields the necessary condition, under the contrary hypothesis
$H\ge K\log R$,
\begin{align*}
 (\Delta-W/K)H
 &\le C_\infty'+\tfrac12(C'+D'+C_{\rm sh})+C_{\rm eq}
       -\mathcal B_*\\
 &\quad+A_*\tfrac12(\log N+\log2)+S\log N+T_v\log2 .
\end{align*}
The script \prg{finite.py} checks the strict reverse inequality at each threshold of
Table~\ref{tab:short}, together with a positive slope $\Delta-W/K>0$ and stability. It uses exact
fractions except for explicitly directed integer rounding. In particular, logarithms are bracketed
using the first $20$ odd powers of $(x-1)/(x+1)$ for $1\le x\le2$. At scale $10^{16}$,
multiplication by the square contracts errors by at least a factor of $9$, so each power loses less
than $9/8$ units and the series tail costs less than $1$ unit; allowing $100$ units for the reduced
logarithm covers these losses and termwise flooring, and the extra scale factors for powers of $2$
are included in the enclosure. All upper measures in the prime sums are rounded up, and every bonus
is rounded down. As an independent cross-check, \prg{audit.py} verifies exact interval overlaps and
$40{,}984$ instances of the Laurent congruence \eqref{eq:primecong} across five smaller profiles.
\end{proof}

\section*{Code Availability and AI Disclosure}
All verification scripts and complete run logs are publicly available in the GitHub repository
\mbox{\url{https://github.com/fbhou/abc-near-quadratic}}. Specifically, \prg{check.py} verifies the
scalar inequalities of Section~\ref{sec:cost}, checks Lemma~\ref{lem:poly} on $280$ sample
parameter triples, and computes Table~\ref{tab:uniform}; \prg{finite.py} certifies all $11$
parameter rows of Theorem~\ref{thm:short} (Table~\ref{tab:short}); and \prg{audit.py} performs
independent interval-overlap and Laurent-congruence checks on five smaller profiles. Commands and
verbatim outputs are recorded in Appendix~\ref{app:repro}.

The mathematical derivations, verification scripts, computations, and initial research notes
underlying this paper were carried out with GPT-6.3 Astra. The English manuscript was prepared and
edited for submission with Antigravity (Gemini 4 Neon). The author selected the problem, guided the
presentation, and takes responsibility for the submission, but has not personally checked the
mathematical arguments or computations line by line. Independent review of the analytical arguments
listed in Remark~\ref{rem:scope} is invited.

\appendix

\section{Reproducing the computations}\label{app:repro}

The verification scripts require Python~3.9 or later with only the standard library (no third-party
packages and no network access). In the repository directory, run
\begin{verbatim}
python check.py
python finite.py
python audit.py
\end{verbatim}
All three scripts complete in under $20$ seconds on a desktop CPU and exit with code~$0$. All
printed inequalities use exact rational or directed integer rounding. The verbatim outputs are:

\medskip\noindent\emph{Output of \prg{check.py}:}
{\footnotesize
\begin{verbatim}
Scalar checks passed. Polynomial spot checks: 280
K 2.5 N 24 sufficient log2(c) >= 500086
K 2.25 N 36 sufficient log2(c) >= 3061323
K 2.1 N 72 sufficient log2(c) >= 49999580
K 2.05 N 132 sufficient log2(c) >= 476880736
K 2.01 N 636 sufficient log2(c) >= 96738885800
K 2.001 N 6384 sufficient log2(c) >= 174651670639040
\end{verbatim}}

\medskip\noindent\emph{Output of \prg{finite.py}:}
{\fontsize{7.3pt}{8.8pt}\selectfont
\begin{verbatim}
N 30 L 30 widths 14/5 23/10 K 13/5 cutoff 3303 slack*10^12 >= 1793144270 constant*10^6 <= 4105121
N 30 L 48 widths 12/5 2 K 5/2 cutoff 4900 slack*10^12 >= 1250729212 constant*10^6 <= 4247397
N 30 L 80 widths 19/10 3/2 K 12/5 cutoff 8369 slack*10^12 >= 755669311 constant*10^6 <= 4383555
N 30 L 200 widths 7/5 1 K 23/10 cutoff 18061 slack*10^12 >= 371948208 constant*10^6 <= 4656261
N 30 L 300 widths 11/10 7/10 K 9/4 cutoff 31826 slack*10^12 >= 214674007 constant*10^6 <= 4735718
N 42 L 750 widths 7/5 9/10 K 11/5 cutoff 67830 slack*10^12 >= 130094328 constant*10^6 <= 6116490
N 60 L 1500 widths 8/5 11/10 K 43/20 cutoff 163903 slack*10^12 >= 59846028 constant*10^6 <= 6799030
N 90 L 5000 widths 8/5 11/10 K 21/10 cutoff 608396 slack*10^12 >= 19343940 constant*10^6 <= 8157482
N 210 L 40000 widths 2 8/5 K 41/20 cutoff 9703739 slack*10^12 >= 2623830 constant*10^6 <= 17648193
N 420 L 640000 widths 8/5 11/10 K 101/50 cutoff 198980713 slack*10^12 >= 181712 constant*10^6 <= 25062366
N 840 L 5000000 widths 8/5 11/10 K 201/100 cutoff 2015921232 slack*10^12 >= 23102 constant*10^6 <= 32281818
\end{verbatim}}

\medskip\noindent\emph{Output of \prg{audit.py}:}
{\fontsize{7.3pt}{8.8pt}\selectfont
\begin{verbatim}
N 30 L 30 aligned embedding/shift pairs 800 polynomial congruences 2364 contact and bonus enclosures passed.
N 30 L 48 aligned embedding/shift pairs 1112 polynomial congruences 5504 contact and bonus enclosures passed.
N 42 L 48 aligned embedding/shift pairs 2172 polynomial congruences 7548 contact and bonus enclosures passed.
N 60 L 48 aligned embedding/shift pairs 3920 polynomial congruences 10462 contact and bonus enclosures passed.
N 90 L 48 aligned embedding/shift pairs 8280 polynomial congruences 15106 contact and bonus enclosures passed.
\end{verbatim}}

\end{document}